\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={When every small alignment works},
pdfsubject={Local interpolation, shared representations and paired supervision}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\op}{\mathrm{op}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathsf T}

\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries When every small alignment works\par}
\vspace{.44em}
{\large Local interpolation and the cost of learning one shared map\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par\vspace{.3em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
Every small group can admit a near-perfect orthogonal fit while no single contraction covers more than a vanishing fraction. On a dictionary of $p^2$ chirps in real dimension $2p$, we classify all nonzero rescalings of the quadratic coefficient. Two are isometries. Every other rescaling admits an exact clipped quadratic rule, yet any one linear contraction reaches absolute score $3/4$ on fewer than $8p$ rows. Binary tests on these small groups give the same answers for every pairing. We quantify what exact scores reveal instead. We then ask how much of the hidden representation a learner needs. With arbitrary real orthogonal mixing, two supplied matches among five random source rows and $2p-1+O(\log p)$ random target rows suffice for exact prediction on the entire catalogue. Four random source rows fail with nonvanishing probability. We also give a sharp complex sample threshold, a prediction rule for unphased lines and noisy wiring bounds. On structured complex panels a fixed independent noise norm of any size allows exact ordering, while coordinated errors of order $p^{-1/2}$ can defeat every estimator. All guarantees concern specified observation models on a finite family.
\end{abstract}

\section{The question behind a successful fit}

Suppose one wishes to translate vectors from one encoder to another. A test draws a few matched examples, fits an orthogonal map, and asks whether it works \emph{on those examples}. Repeating this experiment with overlapping groups may appear to test a common change of coordinates. How much of that conclusion follows even if the test is run on \emph{every} group?

We consider the stronger test in which each target can also be reversed independently. All answers are yes for every pairing of a low-coherence dictionary through a common size. We compare two of those pairings. One admits a global orthogonal map. In the other, even a bank of linear contractions with an unrestricted router needs order $d$ experts for constant coverage. The successful alternative is a fixed product of two reindexed input vectors. We then hide the reindexing, and eventually the entire real coordinate system, from the learner.

The distinction is between two quantifiers. Can a fresh map solve each particular request? Can a single map solve most requests? The next question is which observations identify that map. A full vector label and an \emph{unpaired} list of possible vectors both convey information. Counting only the pairs can obscure most of the information used for learning.

\subsection{Definitions and guide to the results}

For unit pairs $(x_i,y_i)_{i=1}^N$ in $\R^d$, write $f_T(i)=y_i^\T T x_i$. For a nonempty subset $S$ and signs $\sigma\in\{-1,1\}^S$, define the binary observation
\[
 B_\delta(S,\sigma)=
 \ind\{\exists T\in O(d)\ \ \forall i\in S,\quad \sigma_i f_T(i)\ge 1-\delta\}.
\]
Write $K_\delta$ for the largest $1\le k\le N$ for which all these observations through size $k$ equal one. For comparison, let
\[
 C_\gamma=\sup_{\|T\|_{\op}\le1}\frac{1}{N}
 \#\{i: |f_T(i)|\ge\gamma\}.
\]
Counting both score directions and allowing all contractions favors the global competitor. Orthogonal maps are included. An orthogonal fit at score $1-\delta$ has Euclidean error at most $\sqrt{2\delta}$ to the signed target.

\smallhead{An operational interpretation.}
A query uses $Tx_i$ and chooses between a designated key $y_i$ and a fixed rejection score $\gamma$. Scores of a rejection key can be implemented with one extra coordinate fixed by the map. Thus $C_\gamma$ bounds the fraction on which a shared map can select the designated key even with a choice of polarity. This is a score requirement. An argmax among a different set of keys can succeed with a much smaller score. A partially calibrated adapter can contain the same problem on its free orthogonal complement, by placing all the displayed pairs in that complement.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.27\linewidth}p{.33\linewidth}p{.31\linewidth}@{}}
\toprule
Observation & What is accessible & Conclusion for this family\\
\midrule
Local feasibility & All signed decisions up to $1+\delta p/2$ & Identical answers, global coverage $1$ versus $O(1/p)$\\[.5em]
Noisy matched rows & Hidden permutations and phases, known complex slots & Sharp pair count as a function of noise and accuracy\\[.5em]
Matched rows alone & Arbitrary unitary mixing & Order $p$ pairs at fixed accuracy in the clean problem\\[.5em]
Matched pointers & Complex basis and grouped auxiliaries & Fixed independent noise versus coordinated errors of order $p^{-1/2}$ for ordering\\[.5em]
Three line matches & Same panel, arbitrary phases & Exact line prediction with an outside match\\[.5em]
Two random matches & No groups, arbitrary real rotations & Five source and $2p-1+O(\log p)$ target rows for exact prediction\\
\bottomrule
\end{tabular}
\caption{The observation changes between rows. The first row supplies decisions only. Matched observations elsewhere give a full vector or, when explicitly indicated, a complex line.}
\label{tab:guide}
\end{table}

\smallhead{What a positive local test omits.}
The observer in the first row knows the two marginal sets and can choose indices and signs adaptively, with unlimited queries up to the stated size. It does not see the matched vectors, optimal scores or fitted matrices. With paired vectors in hand, a single global algebraic certificate will already distinguish our two instances. Nor does the lower bound apply to evaluating a fixed fit on independent validation data.

\section{An explicit separation}

Let $p\ge11$ be prime and $\chi(u)=\exp(2\pi \mathrm{i}u/p)$ on $\F_p$. Regard $\C^p$ as $\R^{2p}$ with real inner product $\operatorname{Re}(v^*w)$. Define the unit vectors
\begin{equation}
 z_{a,b}(t)=p^{-1/2}\chi(at^2+bt),\qquad a,b,t\in\F_p.
 \label{eq:code}
\end{equation}
We compare $x_{a,b}=z_{a,b}$ with targets $z_{ca,b}$, $c\in\F_p^\times$. A \emph{hard multiplier} means $c\ne\pm1$. The output set always equals the input catalogue. Fixed independent real orthogonal transformations on the two sides preserve the linear comparisons.

\begin{theorem}[Pairings of one dictionary]\label{th:explicit}
For $0\le\delta<1$ all these pairings satisfy $K_\delta\ge1+\lfloor\delta p/2\rfloor$. For $c=\pm1$ we have $C_\gamma=1$ whenever $0<\gamma\le1$. For each hard multiplier every real linear map $T$, including maps that are not complex linear, satisfies
\begin{equation}
 \sum_{a,b} f_T(a,b)^2\le 2\|T\|_F^2,\qquad
 C_\gamma\le\frac{4}{p\gamma^2}.
 \label{eq:frame}
\end{equation}
A bank of $L$ contractions, with arbitrary input-dependent convex mixing, reaches absolute score $\gamma$ on at most a $4L/(p\gamma^2)$ fraction. A bank of $p$ orthogonal experts with an oracle router suffices for exact recovery.
\end{theorem}

For example, at $p=1009$ every signed test through 64 items passes at score $7/8$. Among $1{,}018{,}081$ items, fewer than $0.71\%$ can reach absolute score $3/4$ under one contraction for any hard multiplier. This calculation uses the theorem, without materializing the catalogue.

\subsection{Simultaneous interpolation by polar factors}

Distinct columns in \eqref{eq:code} have inner products of modulus at most $p^{-1/2}$. When the quadratic coefficients agree this is ordinary character orthogonality. Otherwise square the absolute value of the unnormalized sum and group by the difference of its two summation indices. Every nonzero difference produces a nonconstant linear character whose sum vanishes. The zero difference contributes $p$.

\begin{lemma}[Columnwise polar estimate]\label{lem:polar}
If both lists of unit vectors have absolute pairwise inner products at most $\mu$, every signed restriction to $m\le d$ items admits an orthogonal fit with scores at least $1-2(m-1)\mu^2$ after signing.
\end{lemma}
\begin{proof}
Place the selected inputs and signed targets in matrices $X,Y$ with Gram matrices $G,H$. Write $X=U\sqrt G$ and $Y=V\sqrt H$ with $U,V$ having orthonormal columns. A thin singular value decomposition completed at zero singular values gives these choices even at deficient rank. For a coordinate vector $e_i$, the scalar inequality $|\sqrt t-1|\le |t-1|$ on $[0,\infty)$ gives
\[
 \|x_i-Ue_i\|^2=\|(\sqrt G-I)e_i\|^2
 \le\|(G-I)e_i\|^2\le(m-1)\mu^2 .
\]
The same bound holds on the target side. Extend $Ue_i\mapsto Ve_i$ to an orthogonal map and apply the triangle inequality to the two residuals. The score claim follows by squaring the distance between unit vectors.
\end{proof}

\subsection{A global certificate from paired outer products}

\begin{proof}[Proof of Theorem~\ref{th:explicit}]
Lemma~\ref{lem:polar} proves the local statement. For the global bound use the matrix with rows $\operatorname{vec}(y_i x_i^\T)^\T$ in real coordinates. Its row Gram matrix has entries
\[
 H_{ij}=\langle x_i,x_j\rangle_{\R}\langle y_i,y_j\rangle_{\R}.
\]
This is a convolution on $\F_p^2$. Expand each real part as the average of a character and its conjugate. Its kernel on a difference $(a,b)$ is
\[
 \frac1{4p^2}\sum_{e,f\in\{-1,1\}}\sum_{s,t\in\F_p}
 \chi\big(a(es^2+cft^2)+b(es+ft)\big).
\]
Character orthogonality cancels $p^2$ on diagonalization. Each eigenvalue is one quarter the sum over $e,f$ of the number of solutions to
\[
 es^2+cft^2=u,\qquad es+ft=v
\]
at a specified frequency $(u,v)$. Substitute $s=e(v-ft)$ to get a quadratic with leading coefficient $e+cf\ne0$. Every count is at most two. Therefore $\|H\|_{\op}\le2$, proving the energy bound. A contraction has squared Frobenius norm at most $2p$.

A convex mixture reaching absolute score $\gamma$ requires at least one expert reaching that absolute score. Take a union bound. Conversely, at fixed $a$ multiply slot $t$ by $\chi((c-1)at^2)$ to solve the entire block of $p$ items. An oracle can select its block. The cases $c=\pm1$ use respectively the identity and $x_t\mapsto \overline{x_{-t}}$.
\end{proof}

A small vector can have excellent cosine similarity. The estimate on raw scores cannot simply be applied after normalizing the output. Robustness restores an obstruction.

\begin{corollary}[Normalized readout under input error]
Fix $\rho>0$ and $1/\sqrt2<\gamma\le1$. For any real matrix $A$, at most $4p/(\rho^2\gamma^2)$ inputs of any hard pairing have a nonzero output and cosine with their target at least $\gamma$ throughout the closed input ball of radius $\rho$.
\end{corollary}
\begin{proof}
Assume $A\ne0$. Perturb the input both ways along a top right singular vector by $\rho$. Both outputs lie in a cone of half-angle less than $\pi/4$, so their inner product $\|Ax\|^2-\rho^2\|A\|_{\op}^2$ is positive. At the unperturbed input the contraction $A/\|A\|_{\op}$ must attain score greater than $\rho\gamma$. Apply \eqref{eq:frame}.
\end{proof}

\subsection{Exact two-point scores and representation noise}\label{sec:oracle}

The polar argument does not inspect a pairing. \emph{Every} permutation of the $p^2$ rows has this same range of affirmative answers. The binary observation discards the residual variation between these pairings. With the mean optimal positive Procrustes score, two rows suffice to detect a discrepancy. For input and target inner products $a,b$, the score is
\[
 S(a,b)=\frac{\sqrt{(1+a)(1+b)}+\sqrt{(1-a)(1-b)}}2
       =\cos\!\left(\frac{\arccos a-\arccos b}2\right).
\]
Indeed the Gram matrices have a common eigenbasis of sum and difference vectors. The map aligning these directions gives the displayed mean and equal scores at both points, hence also the optimal minimum. Equality to one is equivalent to $a=b$. There can be distinct-block pairs with equality, so a witness must be chosen.

\begin{proposition}[Resolution of an exact score]\label{prop:scores}
For every hard multiplier there is a two-row query for which $1-S(a,b)\asymp1/p$, versus zero for the identity. Keep the inputs exact and independently perturb each target by $N(0,\tau^2 I_{2p}/(2p))$ before unit normalization. At $\tau=o(1)$ the exact score distinguishes the pairings with error $o(1)$. For each fixed $\tau>0$ the distinguishing advantage stays bounded away from zero along large primes. For $\tau\to\infty$, the total variation distance between the two laws tends to zero, even for all target Gram entries on any fixed number of distinct specified rows. Thus the crossover is order one in root mean square vector norm, or order $p^{-1/2}$ in per-coordinate standard deviation.
\end{proposition}
\begin{proof}
Compare the origin to all nonzero labels. The real parts of the overlaps with it have $\sum a^2=(p+1)/2$ including the origin, by averaging the two character signs. Indeed the two supports $\pm(t^2,t)$ meet only at zero. Also $\sum ab=1$, since the analogous supports for the two multipliers meet only at zero. Thus some label gives $A(A-B)\ge1/4$ for $A=\sqrt p\,a$, $B=\sqrt p\,b$. Both have modulus at most one by coherence. This proves the clean deficit by the cosine formula.

Write $D_0=2p$ and $\widehat b$ for the normalized noisy target overlap. Along a subsequence on which $A,B$ converge, using their limits in the next display, we have for fixed $\tau$,
\[
 \sqrt p\,\widehat b\ \Rightarrow\
 \frac{B+N(0,(2\tau^2+\tau^4)/2)}{1+\tau^2},\qquad
 p(1-S(a,\widehat b))\ \Rightarrow\
 \frac18\left(A-\frac{B+N(0,(2\tau^2+\tau^4)/2)}{1+\tau^2}\right)^2 .
\]
Rotate both means into two coordinates. The linear Gaussian terms come from these coordinates, the product term on the other coordinates has the stated Gaussian limit by the central limit theorem, and the norms concentrate. The same argument gives the degenerate limits when $\tau=o(1)$, for which a fixed sufficiently small threshold on the rescaled deficit works. Replace $B$ by $A$ under the identity. The absolute shifts in the two squared Gaussian laws differ since $A(A-B)>0$ and $|A|>0$. Their probabilities below any fixed positive threshold differ strictly, uniformly by compactness of the allowed limit pairs.

For the last claim, generate the noisy Gram matrix one column at a time. Given earlier noisy directions let $\Pi$ project onto their span. For the next clean target $y$ compare its mean to any unit direction normal to that span. The resulting conditional overlap law with a normal mean depends only on the past Gram matrix by rotation invariance. We may choose a closest such mean, at distance at most $\sqrt2\|\Pi y\|$. Gaussian total variation and data processing bound the one-step change by $\sqrt{D_0}\|\Pi y\|/\tau$. For each previous noisy direction $w$ with clean mean $v$, axial symmetry gives
$\E|w^\T y|^2\le |v^\T y|^2+1/(D_0-1)=O(1/p)$.
Conditioning on one of two independent noisy directions and applying this bound twice gives the same order for their mutual squared overlap. Thus except with probability $O_m(1/p)$ the earlier Gram matrix has least eigenvalue at least $1/2$, by bounding each off-diagonal entry for fixed group size $m$. On this event $\|\Pi y\|^2\le2\sum_w|w^\T y|^2$, so $\E\|\Pi y\|=O_m(p^{-1/2})$. Telescoping the conditional laws against the common normal-mean process gives distance $O_m(1/\tau)$.
\end{proof}

This statement concerns a single finite group. Repeated fresh measurements can amplify a weak signal. Independently, one can simply round a score before observing it. The binary theorem concerns that restricted information and imposes no noise law.

\section{How large can universal signed tests be?}

\begin{theorem}[Universal upper bound]\label{th:universal}
If $d\ge2$, $N\ge2d$ and $1\le m\le\min(d,K_\delta)$, then
\[
 m\le1+8(2d-1)\delta .
\]
For $d\ge2$, $N\ge2d$ and $\delta<1/32$, the inequality holds with $m=K_\delta$. The finite-$N$ refinements are \eqref{eq:finite} and \eqref{eq:cubic}. Together with Theorem~\ref{th:explicit}, this gives order $1+\delta d$ in the indicated dimensions.
\end{theorem}

\begin{proof}
For a fixed $m$-set of unsigned pairs let $\Sigma$ be a diagonal matrix of independent uniform signs. By orthogonal Procrustes duality the largest signed sum is $\|X \Sigma Y^\T\|_*$, where the star subscript denotes the nuclear norm. Since $\E \Sigma Y^\T Y \Sigma=I$, concavity of trace square root gives
\[
 m(1-\delta)\le \E_{\Sigma}\tr\sqrt{X \Sigma Y^\T Y \Sigma X^\T}
 \le\tr\sqrt{XX^\T}=\|X\|_*.
\]
Concavity follows also from $\tr\sqrt A=\inf_{B>0}\tr(B+AB^{-1})/2$, by expanding a squared Frobenius norm and taking $B$ tending to $\sqrt A$.

Now sample the subset uniformly. Write $G$ for its input Gram matrix and $Z$ for the full $d\times N$ input matrix. We use the exchangeable determinant comparison in Blanchi \cite[Prop.~4]{blanchi}. For completeness, expand the principal minors of $\det(I+tG)$. The sum of all size-$j$ Gram minors of the full list is the elementary symmetric function of the eigenvalues of $ZZ^\T$. These sum to $N$, so Maclaurin's inequality bounds that function by $\binom dj(N/d)^j$. With $(n)_j=n(n-1)\cdots(n-j+1)$, this gives
\begin{equation}
 \E\det(I+tG)\le
 \sum_{j=0}^m\binom mj t^j\,\frac{(d)_j}{d^j}\frac{N^j}{(N)_j},\qquad t\ge0.
 \label{eq:det}
\end{equation}

Keep the actual population size. Let $\lambda_i$ be the $m$ roots, counted with multiplicity, of the monic normalization of
\[
 \frac{d^{N-m}}{dz^{N-m}}\left[z^{N-d}(z-N/d)^d\right].
\]
By Rolle's theorem they lie in $[0,N/d]$. By the product rule, the polynomial is the expected monic characteristic polynomial of a sample of $m$ numbers without replacement from $d$ copies of $N/d$ and $N-d$ zeros. Consequently the right side of \eqref{eq:det} equals $\prod_i(1+t\lambda_i)$. Jensen's inequality for the logarithm, followed by integration against $t^{-3/2}\,dt/(2\pi)$, proves the sharper test
\begin{equation}
 m\delta\ \ge\ m-\sum_{i=1}^m\sqrt{\lambda_i}.
 \label{eq:finite}
\end{equation}
Indeed $\log(1+tx)$ integrates to $\sqrt x$ by parts. In particular no symmetry of the roots is needed.

For $x_i=\lambda_i-1$, sampling the centered population gives
\[
 \sum x_i=0,\quad
 \sum x_i^2=m(m-1)\frac{N-d}{d(N-1)},\quad
 \sum x_i^3=\frac{(m-2)(N-2d)}{d(N-2)}\sum x_i^2.
\]
To see this, the elementary symmetric sums of order $j$ shrink by the factor $(m)_j/(N)_j$. For centered lists the order two and three sums are respectively $-1/2$ and $1/3$ times the corresponding power sums. Use the third-order upper Taylor polynomial $1+x/2-x^2/8+x^3/16$ for $\sqrt{1+x}$ on $x\ge-1$, valid by the negative fourth derivative and continuity. This gives \eqref{eq:cubic} below. Using instead the monotonic decrease of every coefficient of \eqref{eq:det} in $N$ permits evaluation at $2d$, which yields the stated uniform bound and excludes $m=d$ when $\delta<1/32$.
\end{proof}

In particular the explicit bound is
\begin{equation}
 \delta\ge \frac{(m-1)(N-d)}{8d(N-1)}
       \left(1-\frac{(m-2)(N-2d)}{2d(N-2)}\right).
 \label{eq:cubic}
\end{equation}
For $N/d\to\infty$ and $\delta=o(1)$ this gives $K_\delta\le 1+(8+o(1))d\delta$ since the uniform bound first gives $(m-1)/d=o(1)$ for growing $d$. The improvement need not equal a factor of two at a fixed redundancy or density. For fixed $d,m$ as $N\to\infty$, expansion of the characteristic polynomial gives the monic normalization of $L_m^{(d-m)}(dz)$, where $L$ is the generalized Laguerre polynomial. For $d=50,m=8$ the root deficit in \eqref{eq:finite} is $0.07379$ at $N=100$ and $0.14313$ in the limit. The simpler cubic bound on $m\delta$ at $100$ is $0.07071$.

The signs play a substantive role. With only positive requests the identity pairing supports $m=N$. The spectral objective itself is established in work on nuclear energy of subframes \cite{cahill}. We use its deficit to limit the resolution of a family of signed operational tests.

\section{Learning the product with unknown wiring}\label{sec:learning}

Let $P$ project each complex coordinate onto the closed disk of radius $1/\sqrt p$. The primes are odd. The cases $c=1,-1$ are realized by the identity and $x_t\mapsto\overline{x_{-t}}$, respectively. For every other nonzero $c$, put $r=(c-1)/2$ in $\F_p$ and define
\begin{equation}
 F_c(x)_t=\sqrt p\,\overline{(Px)_{rt}}\,(Px)_{(1+r)t}.
 \label{eq:product}
\end{equation}
Because $(1+r)^2-r^2=c$ and $(1+r)-r=1$, this sends $z_{a,b}$ to $z_{ca,b}$. Both indices are permutations. This is a real quadratic rule on the catalogue, using one conjugated input. Its output norm is bounded by one. For hard multipliers a second option, without conjugation, uses slots $st$ and $(1-s)t$ when $(2s-1)^2=2c-1$. This condition is also necessary for a homogeneous holomorphic quadratic polynomial to be exact on the catalogue. Indeed the monomials have frequencies $(i^2+j^2,i+j)$ on $(a,b)$, so the nonzero character at output $t=1$ requires $i+j=1,i^2+j^2=c$. Here a square includes zero. For $c=5$ one can take $s=2$, giving the two slots $2t,-t$ used in the experiments. Clipping extends these rules off the catalogue and need not be holomorphic.

We use the product libraries only for hard multipliers. At $c=1$ the optional holomorphic formula would reuse slot zero $p$ times, so the wiring argument would fail. We use the identity there. Every displayed product rule for a hard multiplier costs $p$ complex products and is $2$-Lipschitz. This remains true with arbitrary unit phases on products, constant or zero outputs, and any wiring that uses each input at most twice, counting a square twice. Indeed disk projection is nonexpansive. The per-output change is at most $|\Delta x_i|+|\Delta x_j|$, so square and sum. The derivative of an unclipped quadratic away from the catalogue need not have a dimension-independent bound.

The algebra concerns labelled vectors with their phases. Actions on entire bases or rays by Clifford or Galois symmetries \cite{galois} do not on their own prescribe these labelled pairs. In particular calling a hard permutation a unitary implementation would contradict \eqref{eq:frame}.

\subsection{Experiment and rate}

Fix a hard multiplier. Hide the input and target behind unrelated permutations of complex slots and unrelated unit complex phases on each slot. These transformations are fixed for the whole problem. The learner knows the complex slots, the family, $p$ and the required precision. It does not receive either unpaired list. Each clean output slot is an unknown phase times a scaled product of two unknown input slots. Use a known choice of product library. For every hard $c$ we can use \eqref{eq:product}, with the zeroth product represented by a constant $1/\sqrt p$ before the output phase. For a hard multiplier with $2c-1$ square the holomorphic library is an alternative. A constant output uses no input degree. We measure loss by the largest Euclidean prediction error on the entire clean input catalogue.

In one sample the learner receives a vector pair. Each vector may be corrupted by an arbitrary error of Euclidean norm at most $\nu$. Errors can depend on all clean samples. We seek probability at least $3/4$ of loss at most $\eta$ uniformly over the hidden parameters and admissible corruptions. The upper bound uses independent uniform rows. The lower bound even allows the learner to choose any list of catalogue indices before seeing responses, with randomization independent of the hidden parameters. It need not use the proposed architecture.

\begin{theorem}[Noisy pair complexity]\label{th:rate}
Let $0<\eta\le1/5$, $0<\nu\le\eta/1024$ and put $h=\max(\eta,p^{-1/2})$. In each of the two nonadaptive sampling regimes the optimal sample count is
\begin{equation}
 \Theta\left(1+\frac{\log p}{\log(h/\nu)}\right).
\label{eq:rate}
\end{equation}
The upper bound is achieved by a polynomial-time learner whose fitted map is $2$-Lipschitz. At $\nu=0$ a constant number of random pairs suffices for exact prediction with the stated probability.
\end{theorem}

At fixed small positive noise and fixed admissible accuracy, the count grows logarithmically. Once the desired error is smaller than the scale of a single wrong slot, the argument must eliminate wrong connections entirely. The remaining phase estimation is continuous. Every response comprises $p$ complex numbers. The theorem neither counts scalar labels nor models fixed-bit observations.

\subsection{Separation of empirical features}

Rescale by $\sqrt p$, so every clean slot has unit modulus, and clip observed slots to the unit disk. Across $n$ samples use the root mean square norm $\|v\|_n=(\sum_i |v_i|^2/n)^{1/2}$ on a column. The sum of squared column errors is at most $p\nu^2$ on each side.

In the holomorphic library the clean product for an unordered pair $\{s,t\}$, allowing repetitions, is up to phase the character of $(a,b)$ with frequency $(s^2+t^2,s+t)$. These frequencies are distinct. The sum and sum of squares determine the product $st$ and therefore the unordered pair. In the conjugated library use ordered pairs $(s,t)$ with $s\ne t$ for $\overline{x_s}x_t$. Their frequencies $(t^2-s^2,t-s)$ are distinct since the second coordinate is nonzero and division yields $t+s$. Append a single constant candidate of frequency zero shared by all diagonal products. In either library a ratio between distinct products on independent rows is a fixed phase times independent uniform $p$th roots of unity.

\begin{lemma}\label{lem:spacing}
For $0<s_0\le1/32$, with probability at least $3/4$, all distinct clean candidate columns have distance at least $s_0$ even after arbitrary phase alignment, provided
\[
 n\ge C\left(1+\frac{\log p}{\log(1/s_0)}\right)
\]
for a numerical constant $C$.
\end{lemma}
\begin{proof}
If the distance is smaller, at least $3n/4$ ratios lie within $2s_0$ of a common point on the unit circle. Choose one of them as anchor. Each other independent ratio lies within $4s_0$ of it with probability at most
$1/p+2\arcsin(2s_0)/\pi\le1/p+2s_0$.
Condition on the anchor value and take a union over anchor choices, subsets and candidate comparisons. The failure probability is at most
\[
 p^4 n2^n (1/p+2s_0)^{3n/4-1}.
\]
For $p\ge11$ the base is at most $1/11+1/16$. The quantity $\log(1/(1/p+2s_0))$ is bounded below by a positive constant times $\min(\log p,\log(1/s_0))$. The displayed estimate gives the assertion after increasing $C$.
\end{proof}

\subsection{A degree-constrained fit}

For each output and each candidate, compute the residual in $\|\cdot\|_n$ after optimally phasing the observed product. This uses the argument of one complex inner product, with any unit phase at zero. Sort all triples by increasing residual. Accept a triple if its residual is at most $s_0/2$, its output is still free, and its incidences keep every input degree at most two. Ties can be resolved in any fixed order. Retain the fitted phase. Predict zero at every unassigned output. The direct implementation costs $O(p^3(n+\log p))$ arithmetic and comparison operations. The final sparse map takes linear work per query.

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:rate}]
Take $s_0=32\nu/h$ and condition on Lemma~\ref{lem:spacing}. The ratio of $\log(h/\nu)$ to $\log(1/s_0)$ is bounded by two. For any feasible collection of triples with fixed phases, the norm of the change of the residual array from clean to observed, summed in squares over outputs and averaged over rows, is at most $3\sqrt p\,\nu$. Indeed the product map costs at most twice the input error and the labels contribute once. This deterministic argument applies to collections chosen after corruption.

Let $W$ count accepted wrong pairs, and $H$ count true triples whose minimized observed residual exceeds the threshold. A wrong pair has clean residual at least $s_0$ even at its fitted phase. True triples at their true phases have zero clean residual. Applying the perturbation estimate separately to these two feasible collections gives
\[
 W\le36p\nu^2/s_0^2,\qquad H\le36p\nu^2/s_0^2.
\]
At most $H+2W$ outputs remain unassigned. Indeed each unassigned low-residual true pair was blocked at some input. At each input, remove incidences used by accepted correct pairs. The remaining true incidences fit in the remaining capacity before wrong pairs are counted. To make the others fit again it suffices to discard at most one true incidence per capacity unit consumed by a wrong pair. More explicitly, if $b$ slots remain after all acceptances and a missing true pair needs more than $b$ there, then either $b=0$ or this pair is a loop and $b=1$. In the first case all missing incidences there can be charged to wrong ones. In the second case the loop is the only missing pair there and at least one wrong incidence was used. Each wrong feature supplies at most two charges. A true constant can never be blocked at an input.

On correctly selected pairs the fitted observed residual norm is at most that for the true phases, hence at most $3\sqrt p\,\nu$ in aggregate. Returning to clean inputs and labels gives at most $6\sqrt p\,\nu$. For a correct pair the clean absolute error is the same phase error on every row. A wrong pair costs at most two and an unset slot exactly one in rescaled units. The squared uniform error after undoing the scaling is bounded by
\[
 36\nu^2+\frac{4W+H+2W}{p}\le288\nu^2/s_0^2 .
\]
If $h=\eta$ this suffices. If $h=p^{-1/2}$ then $W,H\le36/1024<1$ and both vanish. Only the $6\nu$ phase error remains. For noiseless samples, three indices that affinely span $\F_p^2$ distinguish every character up to phase. Three uniform draws do so with probability $(1-p^{-2})(1-p^{-1})>3/4$. Accept only zero residuals in exact arithmetic.
\end{proof}

The algorithm needs no row labels $(a,b)$ or known slot permutations. Only the proof uses their character structure. It suffices to know which product library contains the rule.

\subsection{Computation and the spherical regime}

With clean data there is no need to sort $p^3$ triples. Index each candidate column by its ratios at the second and third samples to the first. When these three labels affinely span the plane, every key is distinct by character orthogonality on the two independent differences. Sorting $O(p^2)$ keys and looking up the $p$ outputs costs $O(p^2\log p)$ operations and $O(p^2)$ storage in exact arithmetic. Recover the phase from the first sample. This argument does not give the same cost for adversarial approximate matching.

Here is a finite guarantee at the spherical noise level used in the experiments. It applies to either feature library, and needs no claim of an advantage for a degree constraint.

\begin{proposition}[A finite spherical guarantee]\label{prop:wires}
Take $p=127$, $n=128$ independent uniform labels and independent spherical errors of norm $\nu=.10$ on both vectors of each pair. Use clipping as above and the cutoff $.40$ in the fit, taking the actually used product library. With probability greater than $.792$ both the constrained and independent rules choose only the correct features, at all slots, and attain maximum error below $.17$.
\end{proposition}
\begin{proof}
In the rescaled coordinates, each noise entry $Z$ has $\E |Z|^{2j}\le j!\nu^{2j}$ by the beta integral on the complex sphere. Since clipping cannot increase displacement from a clean slot, a Chernoff bound places every column error below $4\nu/3$ except with probability
$2p\exp[-n(r-1-\log r)]$, $r=16/9$. Indeed the squared error divided by $\nu^2$ has moment generating function at most $(1-t)^{-1}$ for $0\le t<1$. Thus every triple changes by less than $.40$, by the product difference bound. Distinct clean features have phase-aligned distance greater than $.80$ if every nontrivial empirical character mean has modulus below $.68$. Testing projections on eight equally spaced directions, Hoeffding and a union bound give failure probability at most
\[
 8(p^2-1)\exp[-n(.68\cos(\pi/8))^2/2].
\]
Consequently only true triples qualify and they are jointly feasible.

For each true output, undo its true phase and let $W$ be the observed label times the conjugated observed feature in one rescaled sample. Then $|W-1|$ is at most the sum of three raw noise magnitudes, with repetition allowed. After undoing the clean per-slot phases, simultaneous conjugation preserves the joint noise law. Hence $\operatorname{Im}W$ is symmetric and its $2j$th moment is bounded by $(3\nu)^{2j} j!$ by Minkowski. As $(2j)!\ge 2^j(j!)^2$, its moment generating function is bounded by $\exp((3\nu)^2t^2/2)$. Except with probability $2p\exp[-n(.10)^2/(18\nu^2)]$ all empirical imaginary parts have magnitude below $.10$. Real parts of those averages exceed $.60$ by the earlier column bound, since the average of $|W-1|$ is below $.40$. Thus each fitted phase has chord error below $.10/.60$ and all clean predictions meet the requested bound. The three failure probabilities sum to less than $.208$.
\end{proof}

\subsection{Why fewer noisy pairs do not suffice}

\begin{proof}[Proof of the lower bound in Theorem~\ref{th:rate}]
Give the learner the input coordinates and all phases. Only the target permutation is unknown. Draw it uniformly and fix the list of $n$ requested rows independently of it. Partition the circle into $Q=\lceil10h/\nu\rceil$ equal arcs and classify each latent output slot by its sequence of arcs on the selected rows. If $Q^n\le p/2$, pairing within classes gives at least $p/4$ disjoint pairs. Choose $r=\lceil2h^2p\rceil$ of them, with tie-breaking independent of the permutation. This is possible since for $p\ge11$, $\eta\le1/5$, one has $r\le p/4$.

On each training row replace the two values of every chosen pair by their midpoint before applying the hidden permutation. The error norm is at most
\[
 \frac{\pi}{Q}\sqrt{2r/p}\le \frac{\pi\sqrt6\, h}{Q}<\nu .
\]
Swapping all chosen latent pairs before the hidden permutation leaves the data unchanged. Over the full catalogue, distinct output slots are orthogonal as functions of the index by the sum over $b$. Hence the two clean rules have root mean squared distance $\sqrt{4r/p}>2\eta$. No prediction rule attains the target on both. This involution preserves the uniform law of the hidden permutation for each realized design. Average success, including learner randomness, is at most $1/2$. Thus some fixed permutation defeats the guarantee. Taking logarithms and using the need for at least one observation gives \eqref{eq:rate}.
\end{proof}

The obstruction is for a nonadaptive design and errors allowed to depend on that design. It applies even with noiseless inputs and direct knowledge of their indices. It gives no lower bound for arbitrary adaptive probing.

\section{What changes when the slots are invisible?}\label{sec:dense}

We start with \emph{complex unitary} mixing, so the complex structure is known. Section~\ref{sec:cloud} treats arbitrary real mixing. Let $U,V$ be unknown unitary matrices and let $c$ be known. For $c=\pm1$ use the two isometries above after clipping by $P$ as the corresponding $F_c$. Use pairs
\[
  (U z_{a,b},\, V z_{ca,b}).
\]
All earlier linear obstructions for hard multipliers survive, since real orthogonal maps absorb $U,V$. The previous search over products in the observed coordinates loses its justification. We compare two experiments using uniform loss on the clean catalogue.

\begin{theorem}[Paired supervision versus unpaired references]\label{th:panel}
With paired catalogue queries alone, even if $U$ is given, success probability greater than $1/2$ at error $\eta<1$ on every instance requires at least $(1-\eta^2)p$ clean pairs. There is an exact procedure with $p$ pairs when $U$ is given and indices may be chosen.

Instead, supply an unordered basis $\{Uz_{a_0,b}\}_b$ on the left and its unordered image $\{Vz_{ca_0,b}\}_b$ on the right, with the block correspondence known. On each side also supply two distinct elements of a single other basis. Their memberships are indicated locally. No relation between the two auxiliary choices is required. Given two true matches at distinct positions in the main block, all $p^2$ outputs can be predicted exactly. One match cannot suffice at error $1/4$ with success probability $3/4$, even if both entire unordered catalogues are given, with the indicated main blocks and no further pairing information.
\end{theorem}

With unknown $U$ and chosen indices, $p$ matched rows from a block and two from a second block also suffice by the second procedure. The lower bound measures unknown target orientation. It is unchanged at $c=1$. The panels are structured side information. For full unordered catalogues one can find blocks by complex orthogonality and locate the corresponding output block after the first match.

\begin{proof}[Paired supervision]
Give the learner $U=I$ and use a Haar-uniform $V$. Each query reveals $V$ on one vector. After at most $n$ queries, even adaptive ones, conditionally on the transcript the restriction to the orthogonal complement of the queried span $S$ is a uniform unitary completion. Indeed each query splits into a known component and a single new direction, whose normalized image is uniform on the remaining sphere. Conditioning on it leaves the same property on the smaller complement. This also covers dependent queries and fixed learner randomness.

Reflect the domain of the completion on $S^\perp$. Both completions have the same conditional law and observations. The catalogue covariance is $I/p$ by summing over $b$, so the mean squared distance between their clean outputs is $4(1-\dim S/p)$. If $n<(1-\eta^2)p$, no predictor can be uniformly accurate on both. The conditional success probability is at most $1/2$. Conversely a full indexed basis determines $V$.
\end{proof}

\subsection{Reconstructing the two coordinate systems}

\begin{proof}[Sufficiency of two matches]
Write the anchors as $b_0,b_0+h$ with $h\ne0$. We do not know these indices. On each side we seek to label the main vectors by $s=(b-b_0)/h$. Their order is shared if these labels can be recovered independently.

On one side suppress the common unitary, write $B_b=z_{a_0,b}$ and let $w_1,w_2$ be $z_{a',c_1},z_{a',c_2}$ with $a'\ne a_0$ and $c_1\ne c_2$. Form
\[
 q_b=\frac{B_b^* w_1}{B_b^* w_2},\qquad r_b=q_b/q_{b_0}.
\]
Completing the square, $B_b^* w_j$ equals a common nonzero factor times $\chi(-(c_j-b)^2/(4(a'-a_0)))$. Thus
\begin{equation}
 r_b=\chi(\omega s),\qquad \omega=\frac{(c_1-c_2)h}{2(a'-a_0)}\ne0.
 \label{eq:signature}
\end{equation}
The first anchor fixes the origin and the second reveals $\chi(\omega)$. Compare with its $p$ powers to label the whole basis. The unknown frequency can differ between the sides.

Let $W_X,W_Y$ carry $z_{0,s}$ unitarily to the corresponding ordered basis vectors. For every index,
\begin{align*}
 Uz_{a,b}&= W_X z_{\alpha,\beta},&
 Vz_{ca,b}&= W_Y z_{c\alpha,\beta},\\
 \alpha&=(a-a_0)/h^2,&\beta&=(b-b_0)/h .
\end{align*}
To verify this, substitute $t'=ht$, multiply by the phase of the zeroth anchor, omitting the normalization, and then apply the hidden unitary. The resulting linear operator agrees with the specified one on an entire basis. Hence $W_Y F_c(W_X^* x)$ solves every pair. Dense changes of coordinates cost $O(p^2)$ per example in a direct implementation.
\end{proof}

\begin{proof}[Necessity of two matches]
Take $U=I$ and $a_0=0$. For uniform $q\ne0$ and $b_*\in\F_p$ use as $V$ the change $t\mapsto qt$ followed by multiplication by $\chi(b_* t)$. All observed sets and main blocks coincide and the correspondence becomes
\[
 (a,b)\longmapsto (cq^2 a, qb+b_*).
\]
Local auxiliary choices may be fixed identically in observed coordinates. A queried input $(a,b)$ with its matched output leaves at least the two equally likely alternatives $q$ and $-q$, with compensating offsets. They give orthogonal targets on $(a,b+1)$. This also holds conditional on a randomized choice of the input. Hence one pair cannot give success above $1/2$ uniformly.
\end{proof}

\subsection{If the observations are complex lines}\label{sec:rays}

If phases are absent, the task must specify whether the prediction is a line or a vector. Write $[v]$ for the complex line spanned by $v\ne0$. Two global phase choices on the output side already give the same observed lines and opposite correct vectors. No number of line matches removes this global ambiguity. Even for line prediction, the linear phase slope across a basis is consequential.

\begin{theorem}[An additional match for projective prediction]\label{th:rays}
Replace every observation of the structured panel by its line, including the two matched main anchors. Retain the two marked auxiliary lines on each side. One additional matched line outside the main block suffices for exact line prediction on every input. Without that extra match uniform recovery can fail even with the complete unordered line catalogues and all main matches.
\end{theorem}
\begin{proof}
Choose arbitrary unit representatives. The auxiliary ratio in \eqref{eq:signature} cancels all main phases and its normalization cancels both auxiliary phases. Order each basis as before. For the new outside match use representatives $w_X,w_Y$. On each side synchronize the ordered basis vectors by replacing $B_s$ by
$\phi(B_s^*w) B_s$, where $\phi(z)=z/|z|$ off zero. This removes all individual basis phases. A change of representative for $w$ multiplies the entire synchronized basis by a common phase.

In the canonical chart, the Fourier coordinates of a nonmain row $(\alpha,\beta)$ are proportional to
\[
 \chi(u s^2+v s),\qquad u=-1/(4\alpha),\quad v=\beta/(2\alpha).
\]
The target has coordinates with parameters $(u/c,v/c)$. Synchronization subtracts the corresponding parameters of the new matched row on each side. Hence in the synchronized source basis, raise every unit phase of an outside input coefficient to the integer power representing $c^{-1}\bmod p$, retain modulus $1/\sqrt p$, and synthesize in the synchronized target basis. The resulting line is correct, including at the extra match. A main input has just one nonzero coefficient and is handled by index. Global phases drop out throughout.

For necessity, act on just the target by the unitary diagonal in the main basis with phases $\chi(\ell s)$, $\ell\ne0$. It fixes every main line and permutes the lines of every other block by shifting $v$ by $\ell$. The entire observed unordered catalogue is unchanged. Auxiliary choices can be kept physically identical with their groupings. Every outside row moves to an orthogonal line. Thus even the missing linear coefficient cannot be treated as immaterial. The argument for sufficiency cancels both coefficients relative to the outside anchor and never estimates an absolute chirp parameter.
\end{proof}

\subsection{Sensitivity of the ordering step}

Suppose every reference is perturbed by norm at most $\epsilon$ and the anchors are still identified by pointers. Each overlap changes by at most $2\epsilon+\epsilon^2$. Relative to its clean modulus, the error is at most $q=\sqrt p(2\epsilon+\epsilon^2)$. If $q\le1/2$ each angle changes by at most $2q$. The ratio in \eqref{eq:signature} therefore has angle error at most $8q$. When $8q<\pi/p$, round \emph{each} observed ratio phase to the nearest $p$th root, including the second anchor, before reading off the index. This gives a sufficient worst-case tolerance of order $p^{-3/2}$. It is an algorithmic guarantee, with no necessity claim.

For correctly ordered bases let $E_X,E_Y$ be the spectral norms of the two basis error matrices. They are at most $\sqrt p\,\epsilon$. The changes of coordinates estimated by multiplying the observed ordered basis by the adjoint Fourier matrix have these same errors. By the Lipschitz bound and $\|F(v)\|\le1$ on the whole space, the clean prediction error of this estimate is at most $2E_X+E_Y$. This last inequality separates discrete ordering mistakes from continuous reconstruction error.

\subsection{A more stable ordering rule}\label{sec:successor}

With $L$ auxiliary pairs per side, normalize each ratio to unit modulus and concatenate them into a vector $R_s\in\C^L$. The clean vectors have the form
\[
 R_s=(\chi(\omega_j s))_{j=1}^L,\qquad R_{s+1}=R_s\odot R_1 ,
\]
where $\odot$ denotes componentwise multiplication. The learner sees an unordered noisy list $\widehat R_s$ with rows zero and one identified. Starting at zero, multiply the current \emph{observed} row by the observed row one and move to the closest observed row in root mean square distance. Require unique nearest neighbors and one cycle visiting every row in order from the designated anchors. Otherwise abstain. Using the newly reached observation at every step avoids accumulating an error in the powers of a single noisy vector.

\begin{proposition}[Ordering from multiple references]\label{prop:reset}
Write $\Delta=\min_{s\ne t}\|R_s-R_t\|_L$ and $e=\max_s\|\widehat R_s-R_s\|_L$ for the root mean square distances. If $6e<\Delta$, the entire order is recovered. If on each side the auxiliary bases differ from the main one and the two indices in each auxiliary pair are drawn uniformly without replacement, independently between pairs, then
\[
 \Pp\{\text{either clean list has } \Delta<1\}\le 2(p-1)e^{-L/8}.
\]
The bases may be chosen without replacement. The deterministic implication requires no independence of the errors.
\end{proposition}
\begin{proof}
The noisy product is within $2e$ of the clean successor. The desired observed successor lies within $3e$ of the product, while any other observed row lies at distance at least $\Delta-3e$. For the second claim condition on the chosen bases. In \eqref{eq:signature} the frequencies are independent uniform nonzero residues. For a fixed nonzero difference the squared distance is an average of independent variables in $[0,4]$ of mean $2+2/(p-1)$. Apply Hoeffding's inequality and a union bound over the $p-1$ differences on each side.
\end{proof}

The deterministic condition uses clean quantities that are accessible in a controlled experiment. A successful cycle check alone need not certify a correct order. The operation on phases is familiar in vector symbolic representations \cite{residue}. The role of the references is to produce these codes from two independently mixed vector lists with no shared frequency labels.

\subsection{Independent versus coordinated errors}\label{sec:noise}

The next result concerns the complete complex panel with $L$ identified pairs of auxiliary rows on each side. It is a theorem about recovering an \emph{order}. The perturbation at an anchor is drawn only once, so it affects every comparison.

\begin{theorem}[Two noise regimes]\label{th:noisyorder}
Take the random auxiliary pairs of Proposition~\ref{prop:reset} with exact pointers. Sampling auxiliary bases with replacement is allowed if repeated observations receive fresh errors.
\begin{enumerate}
\item Perturb every observed vector by an independent uniform spherical vector of length $\epsilon>0$ in $\C^p$, with $\epsilon$ any fixed constant. Write $\sigma^2=2\epsilon^2+\epsilon^4$. A sufficient choice for recovering both orders with probability tending to one is
\[
 L=\lceil C(1+\sigma)^{16}\log p\rceil
\]
for an absolute $C$. Explicit finite conditions are given in \eqref{eq:noisefinite}. With the same probability, maximum clean prediction error is at most $(\sqrt5+o(1))\epsilon$. This latter estimate is useful only for small $\epsilon$.
\item If both clean lists have minimum distance at least one, \emph{arbitrary} coordinated changes of norm at most $1/(200\sqrt p)$ per vector still permit exact ordering. At $\sqrt{2/p}$ per vector even an arbitrary learner with all outside auxiliary rows available can fail. The worst-case order radius on separated panels is therefore $\Theta(p^{-1/2})$.
\end{enumerate}
\end{theorem}

For comparison the initial single-ratio rounding tolerance is only $O(p^{-3/2})$. The second part shows the gain from independent auxiliary frequencies for worst-case errors. The first part permits much larger perturbations, including $\epsilon=1$ and greater, without assuming independence between scores that reuse a physical anchor.

\begin{proof}[Proof of the coordinated assertion]
The phase error in complex modulus of each normalized overlap is at most $2\sqrt p(2\epsilon+\epsilon^2)$, so four factors give $e\le8\sqrt p(2\epsilon+\epsilon^2)<1/6$ at the stated lower radius. Apply Proposition~\ref{prop:reset}. Conversely transpose two unanchored target basis vectors $B_2,B_3$ by a unitary $S$ fixing their orthogonal complement. Replace $V$ by $SV$ in the second world. The main unordered set and both anchor pointers coincide. For every outside vector $C$ present $(C+SC)/2$ in both worlds. By mutual unbiasedness,
\[
 \|SC-C\|=\sqrt2\,|B_2^* C-B_3^* C|\le2\sqrt{2/p}.
\]
All auxiliary groupings are unchanged. The clean distances in latent order are the same. One clean input has two orthogonal possible targets, so no rule can have worst-case expected error below $1/\sqrt2$ on that input. Correct orders in the two worlds are distinct.
\end{proof}

The proof for independent noise in Appendix~\ref{app:noise} uses the first two trigonometric moments of a complex Gaussian with mean one. It gives the power $16$ as a sufficient exponent. We do not know whether that power is optimal.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.13cm,y=.55cm,font=\small]
\foreach \i/\lab in {0/1,1/4,2/8,3/16,4/32}{
 \node at (\i,1.05) {\lab};
}
\node[font=\small\bfseries,text=navy] at (2,2.12) {Auxiliary pairs per side};
\foreach \j/\lab in {0/0,1/0.01,2/0.03,3/0.10,4/0.20,5/0.30}{
 \node[anchor=east] at (-.62,-\j) {\lab};
}
\node[rotate=90,font=\small\bfseries,text=navy] at (-1.92,-2.5) {Noise norm};
\foreach \j/\row in {0/{32,32,32,32,32},1/{0,32,32,32,32},2/{0,32,32,32,32},3/{0,9,32,32,32},4/{0,0,6,32,32},5/{0,0,0,1,28}}{
 \foreach \v [count=\i from 0] in \row {
  \pgfmathtruncatemacro{\tone}{7+2.8*\v}
  \fill[pine!\tone] (\i-.482,-\j-.47) rectangle (\i+.482,-\j+.47);
  \ifnum\v>18 \node[white] at (\i,-\j) {\v};\else \node[navy] at (\i,-\j) {\v};\fi
 }}
\end{tikzpicture}
\caption{Independent spherical perturbations in the structured complex panel at $p=127,c=5$. Trials out of 32 recovering \emph{both} orders. Each side provides $127+2L$ vectors with two matched anchors. Every rejected trial counts as a failure. None of the accepted orders in this sweep was wrong.}
\label{fig:order}
\end{figure}

\section{Random catalogues with no supplied groups}\label{sec:cloud}

The previous ratio rule uses a complete basis and a known complex structure. We now discard both. The observations in this section are \emph{actual} vectors. There is no perturbation. We allow unrelated real orthogonal maps on the two $2p$-dimensional representations. In particular the learner cannot form a latent complex inner product.

Draw two uniform independent labels as matched anchors. On each side draw the remaining labels independently and uniformly with replacement. The anchors appear first in paired order, while no other matches or labels are disclosed. Write $m_X,m_Y$ for the two counts including those anchors. The learner knows $c\ne0$. We require the correct target for \emph{every} clean query. The same conclusions about sufficient counts apply if the anchors are drawn distinct and each side is filled without replacement excluding its anchors. We call that the subset experiment.

\begin{theorem}[Random catalogues and real mixing]\label{th:cloud}
For all sufficiently large primes the following hold, with absolute constants.
\begin{enumerate}
\item Under $O(2p)$ mixing, $m_X=5$ and $m_Y=2p-1+\lceil C\log p\rceil$ suffice with probability $1-O(1/p)$. Fewer than $2p-1$ target observations cannot guarantee exact prediction with probability above $1/2$. In particular the original $p+2$-vector panel fails with real mixing.
\item Under $U(p)$ mixing the sufficient target count improves to $p+\lceil C\log p\rceil$. With $p+s$ target draws for fixed $s\ge0$ in the independent experiment the optimal worst-case exact success probability tends to
$\Pp\{\operatorname{Poisson}(1/2)\le s\}$. In the subset experiment exactly $p$ target observations suffice with probability $1-O(p^{-1/2})$.
\item For either group, four random source observations incur worst-case failure at least $1/4-o(1)$ even with all training labels and the target map revealed. This holds for any fixed maximum error below $1/\sqrt2$ for large primes. A single matched anchor is insufficient even with both complete unordered catalogues.
\end{enumerate}
The algorithms use polynomially many field operations, comparisons and real linear algebra operations with exact inputs. We supply the cyclotomic constants for the finite chart tables. The operation count gives no floating-point precision guarantee.
\end{theorem}

The real result is sharp to first order on the target side and exact in the number of source observations for success tending to one. We do not locate the final logarithmic window for real spanning. The $p$ versus $2p-1$ change measures a span requirement independent of the difficulty of $c$. In particular the conclusions also hold for $c=1$. The nonlinear obstruction in Theorem~\ref{th:explicit} concerns the class of predictors with the pairing fixed, a different question.

\subsection{A chart using only real overlaps}

Take anchors $(a_0,b_0),(a_1,b_1)$ differing in both coordinates, an event of probability $1-O(1/p)$. With $h=b_1-b_0$, use coordinates $(\alpha,\beta)=((a-a_0)/h^2,(b-b_0)/h)$. On the target side use $(c\alpha,\beta)$. As in Theorem~\ref{th:panel} each chart represents the observed vectors by a common isometry of the corresponding type. The anchors become $(0,0),(\kappa,1)$ on the source side and $(0,0),(c\kappa,1)$ on the target side.

For labels $X=(a,b),Y=(r,t)$ in either chart put
\[
 d(X,Y)=\frac{(b-t)^2}{a-r} \quad(a\ne r).
\]
Use the code $d^2$ in the field, identifying a common first coordinate with code zero as well. Give equality its own symbol. For complex observations one may instead use the signed code $d$ with the same special cases. For $a\ne r$, writing $w=z_Y^*z_X$, square completion gives
\[
 pw^2=(-1)^{(p-1)/2}\chi(-d/2),\qquad
 2p(\operatorname{Re} w)^2-1=(-1)^{(p-1)/2}\operatorname{Re}\chi(-d/2).
\]
Indeed the centered quadratic sum has squared modulus $p$ and its conjugate differs by the quadratic character of $-1$, by counting square roots. Thus a real overlap recovers $d$ up to sign by a table of cosines. An overlap of zero can be coded zero, since for different blocks it requires $d=0$ when possible. Equality is recognized by inner product one. These rules intentionally merge some distinguishable cases.

The anchors determine $\kappa$ up to sign from the real code. Choose either root and use $c\kappa$ on the other side. Negating both first coordinates preserves the task and is realized by $x_t\mapsto\overline{x_{-t}}$ on both canonical catalogues. For the unitary version use the signed code to fix $\kappa$ uniquely and the unsigned code thereafter. This last choice keeps the unknown transformations complex linear when fitting the output.

\begin{lemma}[Five observed landmarks]\label{lem:chart}
With probability $1-O(1/p)$ on each side, the first five landmark labels have a unique joint assignment consistent with the two fixed anchors and all unsigned codes among the five. Their five-code profiles distinguish all $p^2$ possible queries simultaneously.
\end{lemma}
\begin{proof}
For the argument only, divide first coordinates by their local nonzero anchor value and multiply numeric $d$ by that value. This preserves equality of unsigned comparisons and puts the anchors at $(0,0),(1,1)$.

\smallhead{Lists of candidates.}
Given two nonzero numeric codes there are at most four choices for signed values $u,v$. For each,
\[
 a=b^2/u,\qquad b^2/u-(b-1)^2/v=1 .
\]
This is a nonzero polynomial equation of degree at most two. With a zero code a point lies on either the horizontal or vertical line through that anchor. The other nonzero code then leaves at most three choices for each of its two signs. Two zeros give at most two common points. Thus each two-anchor list has at most eight entries.

\smallhead{Consistency of two more rows.}
Fix the third row $R=(r,t)$ with $r,t\notin\{0,1\}$, excluding probability $O(1/p)$. Any candidate $R'=(r',t')$ for it obeys the same exclusions. Draw a fourth row $X=(a,b)$, and ask whether some $Y=(A,B)$ preserves its three unsigned comparisons to the proposed landmarks. We show that except on $O(p)$ choices of $X$ this forces $R'=R$ and $Y=X$.

Outside a bounded number of lines all comparisons are numeric and nonzero. Fix three arbitrary signs $e_i=\pm1$ for the three signed values. For landmarks $R_i=(r_i,t_i)$, consisting of the two anchors and $R$, and proposed landmarks $R'_i=(r'_i,t'_i)$, put $v_i=e_i d(X,R_i)$. The equations are linear in $A,B,B^2$:
\[
 v_i A+2t'_i B-B^2=v_i r'_i+(t'_i)^2.
\]
The determinant is a nonzero rational function of $a,b$. Indeed the coefficient of the third $v_i$ is nonzero and it alone has a pole at $a=r$. Thus the proposed $A,B$ are rational functions of bounded degree away from a bounded-degree zero set. Either they solve all equations as rational identities, including that the third unknown equals the square of the second, or the probability of success is $O(1/p)$ by the field polynomial zero bound. Denominators that must be nonzero for an actual solution may be discarded if identically zero.

To classify identities, put $u=b^2/a,\ v=(b-1)^2/(a-1)$ and call the first two signs $e,f$. The discriminant for $B$ after clearing the two-anchor equation is $4eu\,fv(1+fv-eu)$. Up to a nonzero constant and rational squares this is
\[
 R_0=a(a-1)+fa(b-1)^2-e(a-1)b^2 .
\]
Unless $e=f=1$ the latter is quadratic in $b$ with nonzero discriminant over $\F_p(a)$, namely $8a(a-1)^2,-8a^2(a-1),8a(a-1)$ for $(+,-),(-,+),(-,-)$. A squarefree quadratic cannot be a rational square even up to a constant. Thus both signs are positive. The two roots now give $Y=X$ or
\[
 B=\frac{2u}{u-v}-b,\qquad
 A=a\,\frac{(b^2-2b+a)^2}{(2ab-a-b^2)^2}.
\]
In the latter case $A$ restricted to $a=r$ is nonconstant in $b$, as $r\ne0,1$. Both $A,B$ are regular at the generic point of this line. Consequently $(B-t')^2/(A-r')$ has no pole there, unlike $\pm d(X,R)$. In the former case a rational identity forces the same pole $r'=r$, then the same leading coefficient and $t'=t$ by comparing the numerators. This proves the assertion, by a union bound over at most eight candidates and eight sign triples. Apply it to both the fourth and fifth rows to prove unique naming.

\smallhead{All future queries.}
There are at most $4p^2$ unordered distinct pairs sharing the first two codes. A new landmark $(r,t)$ fails to distinguish two different queries $(a,b),(A,B)$ only on the exceptional lines for zero codes or on one of
\[
 (b-t)^2(A-r)=\pm(B-t)^2(a-r).
\]
The plus polynomial is nonzero by comparing coefficients of $t^2$ and $rt$. The minus polynomial has a nonzero $rt^2$ coefficient. Thus a fresh landmark fails with probability $O(1/p)$. The three extra landmarks fail together with probability $O(p^{-3})$, also without replacement by successive conditioning on the finitely many excluded rows. Union bounding proves the claim. No independence between naming and separation events is needed.
\end{proof}

Enumerate the three short candidate lists and check every landmark comparison. Reject if the assignment or any dictionary profile is ambiguous. Store the inverse table for all future inputs. This labels the target references too. If the canonical target matrix $Z$ has full catalogue span and the measured target matrix is $Y$, with vectors as columns, apply $YZ^\dagger$ to the target of the inferred label. Use the real or the complex pseudoinverse according to the model. Thus recovering the function does not require reconstructing the source orientation.

\subsection{Rank, symmetry and sample counts}

As real vectors all chirps lie in the hyperplane $\mathcal H=\{x:\operatorname{Im}x_0=0\}$. Their covariance there is diagonal with value $1/p$ for $\operatorname{Re}x_0$ and $1/(2p)$ elsewhere. Indeed the characters with frequencies $\pm(t^2,t)$ for $t\ne0$ are all distinct. Whitening gives an orthonormal system of functions on the label set consisting of $1$ and $\sqrt2$ times the real and imaginary parts of those characters. In particular the catalogue spans $\mathcal H$. The real Haar-completion proof, with target span dimension $r$ inside $\mathcal H$, gives a mean squared separation of at least $4(2p-1-r)/(2p)$, proving the lower bound including for the original panel.

Even with the full catalogue, the hidden multiplication by $\mathrm i$ on the ambient space is not identifiable up to a global sign. Compose the mixing on the right with reflection of the imaginary zeroth coordinate. This fixes every catalogue point and reverses the complex structure on exactly one coordinate plane. Thus the preceding reconstruction bypasses an unidentifiable object.

\begin{lemma}[Spanning with a logarithmic excess]\label{lem:span}
For $D=2p-1$ over the reals or $D=p$ over the complexes, $D+s$ random rows fail to span the catalogue with probability at most $C\sqrt D(17/16)^{-s}$.
\end{lemma}
\begin{proof}
After whitening and a unitary change among the real system of functions, the feature vector $q$ has entries that are the characters at the distinct frequencies $\{0\}\cup\{\pm(t^2,t):t\ne0\}$. A real projection becomes a Hermitian projection under this change. The complex case uses the positive parabola alone, after multiplying the chirps by $\sqrt p$. Every nonzero frequency difference has at most eight representations. Fix the two signs and the linear frequency difference. Substituting it in the quadratic difference leaves at most two solutions, or, if the quadratic terms cancel, a nonconstant linear equation unless the difference is zero. For a rank-$r$ projection $P$, Parseval and Cauchy--Schwarz within each nonzero difference give
\[
 \E q^*Pq=r,\qquad \operatorname{Var}(q^*Pq)\le 8\|P\|_F^2=8r .
\]
Thus the chance that the next vector hits the remaining rank-$r$ complement is at least $r/(r+8)$ by Cauchy--Schwarz, also for subsets because all previously removed rows project to zero. The failures before each increase are conditionally dominated by a geometric failure count of this success probability. Its generating function at $17/16$ is $r/(r-1/2)$. Iteration and $\prod_{r=1}^D r/(r-1/2)\le C\sqrt D$ give the result by Markov.
\end{proof}

\smallhead{The final complex samples.}
For $p$ distinct complex draws Appendix~\ref{app:rank} proves failure probability $O(p^{-1/2})$ using a finite-parabola argument credited there to Li. With replacement the number of repeated draws among $p+s$ for fixed $s$ converges to $\operatorname{Poisson}(1/2)$. For completeness count equal index pairs. In the $k$th factorial moment, disjoint pairs contribute $(p+s)_{2k}/(2^k p^{2k})\to 2^{-k}$. A graph of $k$ distinct pairs on $v$ vertices with $l$ components contributes $O_k(p^v p^{-2(v-l)})$, vanishing if any component is larger than two. These factorial moments give the Poisson limit. A triple collision has probability $O(1/p)$, so the repeat and pair counts agree with high probability. Conditional on enough distinct draws, the first $p$ distinct labels form a uniform subset. Otherwise the target span is deficient and, under Haar mixing, a missing component has a continuous conditional orientation even in one complex dimension. Exact prediction then has conditional probability zero even with indices. This proves the success limit. In particular an arbitrarily slowly diverging excess suffices for high probability by monotonicity, whereas fixed excess cannot suffice for a limit of one.

The proof of the one-anchor obstruction in Theorem~\ref{th:panel} applies also to random lists. More explicitly, randomize the target by a uniform affine permutation $(a,b)\mapsto(q^2a+u,qb+v)$, $q\ne0$. The translations are fixed by one matched anchor for every value of $q$. The remaining independently sampled unordered observations supply no information about $q$. An input differing from the anchor in its second coordinate then has multiple separated targets. These transformations are already unitary.

\smallhead{If matches must be found in the intersection.}
Two supplied matches need not occur among two independent samples. For independent subsets each of size $m\sim Cp$ the intersection size tends to $\operatorname{Poisson}(C^2)$ by the same factorial moment argument. If an oracle returns a uniform ordered pair from the intersection when available, the probability of failing even to obtain it tends to $e^{-C^2}(1+C^2)$. Conditional selection can also bias the rows. For sizes $m_X,m_Y$, intersection $J\ge2$, the joint mass of fixed subsets and returned pair relative to the anchored subset experiment is
\[
 \frac{(m_X)_2(m_Y)_2}{(p^2)_2 J(J-1)}.
\]
This follows directly by counting subsets containing the two anchors. Thus for $m_X=m_Y=\lceil p\log\log p\rceil$ the extra algorithmic failure probability is at most $O((\log\log p)^4/p)$, while intersection insufficiency vanishes by the hypergeometric variance bound. Independent replacement samples can be deduplicated before applying this argument. Counting match availability is distinct from predicting given the pointers.

\section{Numerical checks and failure cases}

The original simulations use $c=5$ with the holomorphic product. They probe the finite procedures. They provide no evidence that naturally trained encoders obey the character model. Code, per-run observations and protocols accompany the paper. We use double precision and count a trial with a rejected order as unsuccessful. Reported worst errors on accepted trials are maxima over all $p^2$ clean inputs.

\smallhead{Algebra checks.}
For primes $11,13,17,19$ we diagonalized the real product Gram matrix directly and matched every eigenvalue to integer frequency counts to within $10^{-11}$. At $p=17$ the top eigenvalue is two. We also checked the polar construction on 100 random signed subsets for each of nine primes through 509. At 509 the smallest observed signed score for 32 items was $0.9856$ rounded to four decimals, above the guaranteed $0.8781$. The sampling does not certify the universal statement.

\subsection{Known slots with hidden wiring}

At $p=127$ we drew independent random slot permutations and phases on both sides in each of eight trials. Training rows were sampled with replacement. Each vector received independent spherical noise of norm $0.10$. After clipping, the two product selectors used an empirical root mean square cutoff of $0.40$ in rescaled units. This is a stress test outside the small-noise constants of Theorem~\ref{th:rate}. We also fitted real orthogonal Procrustes, real minimum-norm least squares and complex kernel ridge regression with kernel $(x^*z)^2$ on original-scale vectors and ridge $10^{-5}$. All methods received the same clipped training data. The kernel allows all degree-two products but does not promote a single product per output.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}r rrrr rr@{}}
\toprule
 & \multicolumn{4}{c}{Mean squared vector error on unseen rows} & \multicolumn{2}{c}{Sparse product}\\
\cmidrule(lr){2-5}\cmidrule(l){6-7}
Pairs & Orthogonal & Linear & Kernel & Product & Correct wires & Max. error\\
\midrule
2 & 2.004 & 1.008 & 1.000 & 1.98936 & 0.20\% & 1.5895\\
4 & 2.001 & 1.016 & 1.000 & 1.56069 & 20.28\% & 1.4416\\
8 & 2.001 & 1.032 & 1.000 & 0.00191 & 100.00\% & 0.0476\\
16 & 2.000 & 1.067 & 0.999 & 0.00097 & 100.00\% & 0.0350\\
32 & 1.999 & 1.144 & 0.998 & 0.00049 & 100.00\% & 0.0244\\
64 & 2.002 & 1.339 & 0.996 & 0.00022 & 100.00\% & 0.0163\\
128 & 2.005 & 2.030 & 0.993 & 0.00011 & 100.00\% & 0.0114\\
256 & 2.012 & 178.104 & 0.985 & 0.00006 & 100.00\% & 0.0087\\
\bottomrule
\end{tabular}
\caption{Eight trials per setting. Means use 1,024 distinct unseen rows per trial. Correct wires count exact unordered pairs of input slots. The final column rounds up the largest Euclidean error across all 16,129 inputs and all eight trials. The unregularized linear fit is unstable close to its 254-dimensional interpolation threshold.}
\label{tab:wires}
\end{table}

At eight pairs, the independent selector without a degree constraint matched the constrained fit in all runs. At four it found more correct wires on average ($23.52\%$) and both methods usually failed. The signal in Table~\ref{tab:wires} is the use of sparse products. It does not demonstrate a benefit of the degree rule in ordinary spherical noise. With exact training vectors, both selectors recovered every connection at four pairs in all trials.

We also placed the entire noise budget in one input and one output slot, fixed across examples, with fresh random directions. At four examples the constrained selector predicted within $0.25$ on every unseen test item versus $75.57\%$ for independent selection. The constrained fit left $2.07\%$ of outputs unset on average. At sixteen examples both procedures left $2.36\%$ unset and had maximum vector error below $0.154$. This ablation concerns one concentrated error pattern.

\subsection{Dense changes of coordinates}

As a negative control, replace the two slot permutations and phases by independent Haar unitary matrices. With eight clean pairs the slot search at tolerance $10^{-6}$ left every coordinate unset in all eight trials. Using the unpaired panels and two match pointers of Theorem~\ref{th:panel}, the maximum prediction error over all inputs was below $3\cdot10^{-15}$. Preserving the anchors but using the remaining supplied orders directly gave maximum error $\sqrt2$ to numerical precision. Direct rounding of \eqref{eq:signature} still succeeded in all eight trials after independent spherical perturbations of norm $0.001$ per reference. At $0.01$ it rejected all eight orderings.

After observing that failure, we tested the multiple-reference procedure on 32 draws with fresh auxiliary panels. The first eight used the original rotation seeds. We sampled distinct auxiliary bases on each side, drew independent ordered pairs within them and used nested prefixes of the panels at different $L$. Noise directions were held fixed across noise magnitudes. The clean data and intended order were reserved for scoring.

In Figure~\ref{fig:order}, at noise $0.10$, eight auxiliary pairs gave 32 correct recoveries with worst prediction error below $0.193$. Repeatedly taking powers of the noisy anchor without returning to the observed rows gave zero successful trials at that setting. At noise $0.20$ and sixteen pairs, the worst error was $0.369$ or less despite perfect ordering. At $0.30$ and 32 pairs, four trials rejected and the worst error on accepted trials rose to $0.535$ or less. Ordering success and prediction accuracy are separate measurements. The sufficient test $6e<\Delta$ did not hold in any of the 32 trials at noise $0.10$ and eight pairs. Theorem~\ref{th:noisyorder} gives a different sufficient condition. We examine its finite interpretation below.

\subsection{Finite transition and new tests}\label{sec:holdout}

We can test a much less conservative prediction than the worst-case distance rule. In each auxiliary overlap matrix use the exact mean and add independent circular complex Gaussian errors of variance $\sigma^2/p$ per entry. Within this matrix reuse the same entries everywhere, including the two anchors. The surrogate keeps the one-comparison marginal approximation of Appendix~\ref{app:noise}. It discards dependence between distinct noisy overlaps, so it is a numerical model for the transition, not a consequence of the marginal bound.

For each of this surrogate and the original spherical model, 384 fresh independent two-panel trials used $p=127$. We held each trial's directions and nested auxiliary prefixes fixed across settings. A success requires every true successor on both sides to win strictly. We used a Fourier coordinate system in the main basis, legitimate by rotation invariance, and all new seeds. Table~\ref{tab:holdout} gives the results. At $.10$ and $L=8$ the surrogate predicts $380/384$ and the fresh spherical trials yield $383/384$ (one-sided exact binomial 95\% lower bound $.9877$ for the latter single setting). At $.30$ the change from 16 to 32 pairs matters in both models. Neither test estimates the minimum $L$ at high noise.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Noise & Model & $L=1$ & 4 & 8 & 16 & 32\\
\midrule
$.10$ & Gaussian overlaps & 0 & 78 & 380 & 384 & 384\\
      & Spherical vectors & 0 & 86 & 383 & 384 & 384\\
$.20$ & Gaussian overlaps & 0 & 0 & 41 & 376 & 384\\
      & Spherical vectors & 0 & 0 & 50 & 380 & 384\\
$.30$ & Gaussian overlaps & 0 & 0 & 0 & 2 & 340\\
      & Spherical vectors & 0 & 0 & 0 & 5 & 333\\
\bottomrule
\end{tabular}
\caption{Joint order recoveries out of 384 trials per model and setting. These are independent seed groups from Figure~\ref{fig:order}. Within a group the columns are paired measurements.}\label{tab:holdout}
\end{table}

\smallhead{Random real catalogues.}
We sampled independent dense real Gaussian QR transformations with sign correction, two iid anchors, and iid extra observations on each side. Each target count was $2p-1+\lceil3\log p\rceil$, a finite probe of rank, without substituting the constant three into the high-probability claim. The four multipliers $2,5,7,p-3$ were cycled across trials. We compared five landmarks to an eight-landmark version checking the extra comparisons as well, reusing random draws. With five landmarks per side the two charts succeeded in $38/96,35/64,27/32$ trials at $p=31,61,127$. With eight they succeeded in $89/96,57/64,32/32$. All failures in the latter case were degenerate anchors. Figure~\ref{fig:real} shows the paired outcomes. The measured target rank equalled $2p-1$ in every trial at threshold $10^{-11}$. On each success we evaluated every one of the $p^2$ queries. The largest error was below $3.3\cdot10^{-14}$. The finite rejection rates matter despite the asymptotic result.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.88cm,y=.79cm,font=\small]
\foreach \x/\lab in {0/0,2.5/25,5/50,7.5/75,10/100}{
  \draw[graytext!25] (\x,-.45)--(\x,4.85);
  \node[text=graytext] at (\x,5.15) {\lab\%};
}
\foreach \y/\p/\a/\b/\ca/\cb in {4/31/3.9583/9.2708/38/89,2.2/61/5.46875/8.90625/35/57,.4/127/8.4375/10/27/32}{
  \node[anchor=east,text=navy] at (-.2,\y) {$p=\p$};
  \fill[clay] (0,\y+.06) rectangle (\a,\y+.62);
  \fill[pine] (0,\y-.62) rectangle (\b,\y-.06);
  \node[anchor=east,white,font=\small\bfseries] at (\a,\y+.34) {\ca};
  \node[anchor=east,white,font=\small\bfseries] at (\b,\y-.34) {\cb};
}
\fill[clay] (1,-1.25) rectangle (1.36,-.95);
\node[anchor=west] at (1.5,-1.10) {Five landmarks};
\fill[pine] (5.6,-1.25) rectangle (5.96,-.95);
\node[anchor=west] at (6.1,-1.10) {Eight landmarks};
\end{tikzpicture}
\caption{Exact prediction after real mixing. Bar lengths give the fraction of runs recovering every output. Numbers inside give successes in 96, 64 and 32 trials respectively. The two matched anchors are included in both landmark counts.}
\label{fig:real}
\end{figure}

\smallhead{Other checks.}
Earlier clean complex subset trials used five landmarks and signed comparisons, with a square target matrix. The procedure recovered every output in $93/96$ trials across $p=31,61,127$. Two anchors were degenerate and one assignment ambiguous. The largest observed target condition number exceeded $1600$, so this clean count should not be used as a stability estimate. The projective test independently randomized every reference and query phase and both dense complex rotations. Across all hard multipliers at $p=11,13,17,19,31$ and four multipliers at $61$, the largest error after aligning a scalar phase per prediction was below $7\cdot10^{-14}$. We also checked the product and frame bound for all hard multipliers at these six primes, the finite-population deficits, and the two Bessel moments by radial quadrature.

\section{Related questions and limits}

\smallhead{Competing predictions.}
Predictive multiplicity distinguishes the population on which alternative classifiers can disagree from the disagreement attainable by one competitor \cite{marx}. Universal perturbation certification exploits the shared perturbation constraint \cite{zeng}. Xu and Singh \cite{xu} study perturbations common to groups of inputs. We ask for the information left after retaining \emph{all} signed group feasibility decisions of bounded size. The identity and a hard multiplier in Theorem~\ref{th:explicit} have identical binary answers through the stated scale. Theorem~\ref{th:universal} bounds this scale for large catalogues. The appendix extends this distinction to exponentially large random catalogues, without the product learner.

\smallhead{Representation alignment.}
Stitching experiments test interchangeability of neural representations through a learned adapter \cite{bansal}. ICA can expose geometry in embeddings \cite{ica}. Distributional symmetries already play a central role in work on identifying unpaired maps \cite{syrota,shrestha}. Chien and Waldron \cite{chien} study projective symmetry via finite-frame invariants. The chart here exploits actual vectors, a specific latent pairing and a known sampling mechanism. The projective theorem concerns a different task with a third matched line. The real theorem recovers the function without identifying the complex structure. None gives an unrestricted alignment algorithm.

\smallhead{Geometry and memory.}
The bases in \eqref{eq:code} are classical \cite{mub}. Subframe spectra and nuclear energy have a substantial literature \cite{haikin,cahill,blanchi}. Multiplicative binding is well established \cite{alstm,clarkson,residue}. Guo et al.\ \cite{guo} study a Hebbian memory required to handle all assignments on chosen dictionaries. Here we exhibit a particular permutation limiting \emph{every} contraction on fixed dictionaries. Our product rule stores structure of the permutation. It does not store $p^2$ arbitrary values. The sparse learner also relates to polynomial recovery \cite{andoni}, while its ambiguity bound is related to feature matching \cite{collier,dai}. The separate corruption budget on each vector and the maximum error over a finite input family enter both sides of Theorem~\ref{th:rate}.

\smallhead{An empirical question.}
Does an analogous benefit survive on frozen encoders without a supplied basis or a known multiplication law? A meaningful test would fix a paired budget and a separate unpaired budget, learn candidate coordinates only on training data, and compare the resulting map with ridge, orthogonal, sparse polynomial and nonlinear fits on the same held-out pairs. A favorable training residual or an attractive ordering on its own would have little force. The present analysis gives no such result for natural representations.

\appendix
\section{Exponential dictionaries without a special product rule}\label{app:large}

A concern about the main separation is that the catalogue size is only quadratic. We give a different construction to show that keeping the entire set of local decisions can lose exponentially much in coverage. This proof also isolates a role for volume that is weaker than requiring all singular values to be near one.

\begin{theorem}\label{th:random}
There are positive numerical constants $c,c_0,C$ such that for $0<\delta<c_0$ and $\delta d$ sufficiently large, there is a dictionary of $N=2\lfloor\exp(c\delta d)\rfloor$ real unit vectors with two pairings. Both have $K_\delta\ge\lfloor c\delta d\rfloor$. One fits the identity. In the other, every orthogonal map attains $|f_T|\ge1-2\delta$ on at most $C\delta d$ rows. The last conclusion also holds for contractions after adjustment of the constants.
\end{theorem}

Take independent uniform points on the sphere. The second pairing swaps the points in prescribed disjoint pairs. In the following bounds write $\lambda=\delta d$. The letter $c$ in the theorem will be chosen small and then $\lambda $ large. All auxiliary constants below are absolute.

\subsection{A uniform volume estimate}

With probability tending to one as $\lambda $ increases, every $m$-subset of the dictionary with $m\le c\lambda$ has Gram matrix $G$ satisfying
\begin{equation}
 -\log\det G\le \delta m/4 .
 \label{eq:volume}
\end{equation}
For a fixed ordered subset, let $R_j$ be the squared length left by projecting column $j$ off its predecessors. Then $\det G=\prod_j R_j$. For $j>1$ the conditional law is beta with parameters $(d-j+1)/2,(j-1)/2$, by representing a uniform direction with independent standard normal coordinates. The first residual is one. For $t=\lfloor d/8\rfloor$ and $m\le d/4$, the beta integral gives
\[
 \E R_j^{-t}=\prod_{\ell=1}^t
 \left(1+\frac{j-1}{d-j+1-2\ell}\right)
 \le \exp(2t(j-1)/d).
\]
Multiply conditional moments and apply Markov's inequality. Failure on this set has probability at most $\exp(-t\delta m/4+t m^2/d)\le\exp(-c_1 \lambda m)$ for $c$ small. Since there are at most $N^m$ sets, a geometric series proves \eqref{eq:volume}.

Fix one of the two pairings, a selected subset of size $m\le c\lambda$ and signed targets. Give the rows arbitrary nonnegative weights summing to one, and order them by decreasing weight. Orthogonalize the input and signed target columns in this order. Map the first orthonormal list to the second. With $h_j=1-R_j$ on the left and $g_j$ defined similarly on the right, the signed score is at least
\[
 \sqrt{(1-h_j)(1-g_j)}-\sqrt{h_jg_j}
 \ge1-\tfrac32(h_j+g_j).
\]
Every prefix of length $l$ satisfies $\sum_{j\le l} h_j\le\delta l/4$ by \eqref{eq:volume} and $1-r\le-\log r$, and likewise for $g_j$. Summation by parts gives weighted average score at least $1-3\delta/4$.

The orthogonal map here may depend on the weights. Apply finite-dimensional bilinear minimax to the compact convex sets of weights and contractions. One contraction now gives the claimed scores simultaneously. Let $A$ be its compression between orthonormal bases of the two $m$-dimensional spans. Since $2m\le d$, augment the target basis by $m$ perpendicular directions. Map the source basis by the isometry
\[
 \begin{pmatrix} A\\ (I-A^\T A)^{1/2}\end{pmatrix}
\]
in this enlarged basis, and extend orthogonally. This realizes the same scores. The volume event is simultaneous in all subsets, so no union bound over signs, orders or weights is needed.

\subsection{A uniform obstruction to a common fit}

We first bound the probability of a good fit between two \emph{independent} $d\times m$ matrices $X,Y$ of uniform unit columns, $2\le m\le d$. Put
\[
 Z=\min_{Q\in O(d)}\|QX-Y\|_F .
\]
There are constants $a,b>0$ such that for all sufficiently large $m$,
\begin{equation}
 \Pp\{Z\le a m/\sqrt d\}\le 2\exp(-b m^2).
 \label{eq:small}
\end{equation}
We give details because an additive error of order $\exp(-b d)$ from normalizing the columns need not survive the later union bound.

First put $H=X^\T X-Y^\T Y$. For a uniform spherical direction a fixed coordinate has second moment $1/d$ and fourth moment $3/(d(d+2))$. Thus $\E\|H\|_F^2=2m(m-1)/d$ and $\E\|H\|_F^4\le C m^4/d^2$ by Cauchy--Schwarz on the squared entries. Paley--Zygmund gives $\|H\|_F\ge c_2m/\sqrt d$ with constant probability. Also $\|X\|_{\op}+\|Y\|_{\op}$ is at most a numerical constant with probability tending to one. For instance, write each as a Gaussian matrix with columns divided by their lengths. The lengths exceed $\sqrt d/2$ simultaneously except with probability $O(d e^{-c_3d})$ by the chi-square tail bound. Nets of radius $1/4$ of the two unit spheres have sizes at most $9^d,9^m$. The Gaussian tail bound for each bilinear form, followed by the net approximation factor two, bounds the unnormalized operator norm by $C\sqrt d$ with overwhelming probability. Since
\[
 \|H\|_F\le(\|X\|_{\op}+\|Y\|_{\op})Z,
\]
we have $Z\ge4a m/\sqrt d$ with probability bounded below for small fixed $a$.

Now use the two \emph{unnormalized} Gaussian matrices divided by $\sqrt d$ and call the corresponding minimum $Z_G$. It is $\sqrt{2/d}$-Lipschitz in the standard Gaussian entries. Writing $r_i$ for the $2m$ column lengths after scaling, we have
\[
 |Z-Z_G|\le B=\sqrt{2\sum_i(r_i-1)^2},\qquad
 \E B^2\le 8m/d
\]
by $(r_i-1)^2\le(r_i^2-1)^2$. Hence $B\le a m/\sqrt d$ with probability tending to one. The preceding positive-probability lower bound gives $Z_G\ge3a m/\sqrt d$ with probability bounded below. Standard Gaussian Lipschitz concentration about its mean then implies $\E Z_G\ge(5/2)a m/\sqrt d$ for all sufficiently large $m$, and
$\Pp\{Z_G\le2a m/\sqrt d\}\le\exp(-b m^2)$. Crucially, $B$ depends only on radii and is independent of $Z$. Intersect the event on the left of \eqref{eq:small} with $B\le a m/\sqrt d$, and divide by the probability of this latter event, at least $1/2$. This proves \eqref{eq:small}.

Take $m=\lceil C_1\lambda \rceil$ with $C_1$ large enough and then $c_0$ small enough for $m\le d$. From any $2m$ matched rows of the swapped pairing, choose $m$ disjoint edges and one orientation per edge. For a fixed such choice and fixed signs the two lists are independent uniform columns. Orthogonal alignment at signed score at least $1-8\delta$ forces $Z\le4\sqrt{\delta m}\le a m/\sqrt d$. A union over at most $(2N)^m$ choices with signs in \eqref{eq:small} gives vanishing probability by enlarging $C_1$. Finally, for a contraction $T=Q\sqrt{T^\T T}$ with orthogonal polar completion, $\|Qx-Tx\|^2\le1-\|Tx\|^2$ on unit vectors. If $Tx$ achieves signed score $1-2\delta$ or higher, it is within $2\sqrt\delta$ of the signed target and within $2\sqrt\delta$ of $Qx$. Thus $Q$ attains at least $1-8\delta$ on all those rows. This proves Theorem~\ref{th:random}. \hfill$\square$

\section{The final complex rank step and the four-row obstruction}\label{app:rank}

\subsection{The square complex sample}

The following elementary zero-count bound uses the cyclotomic recurrence described in Li's indexed abstract \cite{li}. The sharper total-support theorem reported there is not needed. We give the derivation to distinguish this application from a new uncertainty principle.

\begin{lemma}
A proper complex subspace contains at most $2p-1$ catalogue points.
\end{lemma}
\begin{proof}
Let $E$ be the labels of points in this subspace. For $\omega=\chi(1)$ there is a nonzero solution to
$\sum_x c_x\omega^{a x^2+b x}=0$ for every $(a,b)\in E$.
The linear system has entries in $\mathbb Q(\omega)$, hence row reduction and clearing denominators give a solution in $\mathbb Z[\omega]$. Divide out common powers of $\omega-1$ until some coefficient remains nonzero modulo $\omega-1$. This terminates since the latter element has absolute field norm $p$.

Modulo the integer $p$, the ring is $\F_p[s]/(s^{p-1})$, $s=\omega-1$, by the cyclotomic polynomial. Change to $t=\log(1+s)$, truncating at degree $p-2$. The substitution has linear coefficient one and inverse $\exp t-1$. Every needed denominator is prime to $p$. Write $c_x(t)$ for the reduced coefficients and define
\[
 \sum_{h=0}^{p-2} t^h Q_h(a,b)
 =\sum_x c_x(t)\sum_{i=0}^{p-2}\frac{t^i}{i!}(a x^2+b x)^i\pmod {t^{p-1}} .
\]
All $Q_h$ vanish on $E$, have degree at most $h$, and satisfy $\partial_b^2 Q_h=\partial_a Q_{h-1}$ with $Q_{-1}=0$. Some moment $\sum_x c_x(0)x^d$ for $0\le d\le p-1$ is nonzero by Vandermonde invertibility. Write $d=2u+v$ with $v=0$ or $1$. The coefficient of $a^u b^v$ in $Q_{u+v}$ equals this moment divided by $u!v!$. Thus the first nonzero polynomial $Q_j$ has $j\le(p-1)/2$.

By the recurrence $Q_j=A(a)+bB(a)$. For each $a_*$ let $m$ be the lesser vanishing order of $A,B$ there, interpreting the zero polynomial as infinite order. The sum of these $m$ is at most $j$. If $j+m\le p-2$,
\[
 \partial_b^{2m} Q_{j+m}(a_*,b)=\partial_a^m Q_j(a_*,b)
\]
is nonzero of degree at most one in $b$. Since the initial degree is below $p$, $Q_{j+m}(a_*,b)$ is nonzero of degree at most $2m+1$. Thus at most $2m+1$ labels of $E$ have first coordinate $a_*$. If $j+m>p-2$, necessarily $j=m=(p-1)/2$ and the same bound is trivial. Sum to obtain $|E|\le p+2j\le2p-1$.
\end{proof}

After $p-1$ distinct draws, at most $p$ unseen catalogue points are in their span. The probability that the final draw lies in the previous span is at most $p/(p^2-p+1)$. On any dependent unordered sample of size $p$, a minimal dependence has at least $1+\sqrt p$ entries. Indeed take its inner product with a row having maximum coefficient modulus and use coherence. Each such entry belongs to the span of the rest. By exchangeability the conditional probability that the last row is in the span is then at least $(1+\sqrt p)/p$. Thus rank failure probability is at most $p^2/((1+\sqrt p)(p^2-p+1))$.

\subsection{Why a fifth source observation matters}\label{app:four}

Take unordered query labels $X=(a,b),Y=(c',d)$ with both coordinates different. Put $m=(b+d)/2$, $e=(d-b)/2$ and $J=(c^\prime-a)/(4e)$. A landmark $(A,B)$ at which the two numeric signed comparisons agree satisfies
\[
 A=\frac{c'(B-b)^2-a(B-d)^2}{(B-b)^2-(B-d)^2}
   =\frac{a+c'}2+J(B-m)+\frac{Je^2}{B-m}.
\]
For $B\notin\{b,d,m\}$ both denominators in the signed comparisons are nonzero. The \emph{unsquared complex overlaps} also coincide. The ratio $(a-A)/(c'-A)$ is a nonzero square, so a variable change makes the centered quadratic sums identical. The linear-term phases are equal by construction.

Each pair gives $(p-3)_4$ ordered distinct landmark quadruples. These classes are disjoint. Agreement on four distinct $B$ values forces the rational functions to coincide since clearing the denominators gives a polynomial of degree at most three. The pole gives $m$, the polynomial part gives $J,(a+c')/2$, and the residue divided by $J$ gives $e^2$. Negating $e$ only exchanges the queries. Thus a uniform ordered distinct four-sample encounters this obstruction with probability
\[
 q_p=\frac{p^2(p-1)^2(p-3)_4}{2(p^2)_4}=\tfrac12+O(1/p).
\]
Four independent draws are distinct with probability $1-O(p^{-2})$.

Give the learner all training labels and the target transformation. Under Haar source mixing $U$, on this event the projections of $z_X,z_Y$ onto the source landmark span coincide and their residuals have equal norms. Some unitary $H$ fixes that span pointwise and sends $z_X$ to $z_Y$. Couple $U$ and $UH$, which have the same conditional law. The observations and one physical input $Uz_Y=UH z_X$ coincide, but the two required outputs are separated by at least $\sqrt{2-2/\sqrt p}$. Thus worst-case failure is at least $q_p/2$ for the subset experiment at error strictly below half that separation. The unitary family is a subclass of real mixing. This completes the proof of Theorem~\ref{th:cloud}.

\section{Proof for independent reference noise}\label{app:noise}

\begin{proof}[Proof of Theorem~\ref{th:noisyorder}, independent case]
Fix the chosen auxiliary bases. On one side write $B_i$ for main row $i$ in the correct order and $C_q$ for the $q$th row of one auxiliary basis, as column vectors. Put $\phi(z)=z/|z|$ away from zero. For a row $s$ and a proposed successor $j$, put
\[
 n_i=\ind_{\{i=1\}}+\ind_{\{i=s\}}-\ind_{\{i=j\}}-\ind_{\{i=0\}} .
\]
At most four entries are nonzero and $|n_i|\le2$. Let $g_i$ be the independent main noise directions and $z$ a fresh uniform unit direction. Define
\[
 U_q(z)=\prod_{i:n_i\ne0}
 \phi\!\left(\sqrt p\,(B_i+\epsilon g_i)^*(C_q+\epsilon z)\right)^{n_i},
 \quad F_q=\E_z U_q(z),\quad M=p^{-1}\sum_q F_q.
\]
Zero overlaps have probability zero. In this component the real score for successor $j$ is the real part of $U_q(z)\overline{U_v(z')}$ for distinct random labels $q,v$ and fresh independent errors. Conditional on all main noise, its expectation is exactly
\begin{equation}
 \frac{p|M|^2-p^{-1}\sum_q |F_q|^2}{p-1}.
 \label{eq:cond}
\end{equation}

\smallhead{Signal in the conditional mean.}
For fixed $q$, all coordinates of $C_q$ in the $B$ basis have equal magnitude. A diagonal unitary removes their phases. Rephasing the individual main rows back to the standard basis preserves the joint spherical noise law. Thus
\[
 \E_g F_q=\alpha_{p,n}\prod_i\phi(B_i^*C_q)^{n_i}
\]
with coefficient depending only on $p,\epsilon$ and the pattern of the multiplicities. By completion of the square the product on the right is a constant phase times a character in $q$ whose frequency is proportional to $1+s-j$, with nonzero factor of proportionality. Hence $\E_g M=0$ for every incorrect successor and has modulus $|\alpha_{p,n}|$ for the correct one.

\smallhead{Phase moments at finite dimension.}
The marginal calculation is a projected isotropic normal moment \cite{mardia}. We include details to fix the complex variance convention. For $\sigma>0$ let $Z$ be standard circular complex Gaussian, $\E |Z|^2=1$. The first two moments $\mu_j=\E\phi(1+\sigma Z)^j$ are
\begin{align}
 \mu_1&=\frac{\sqrt\pi}{2\sigma} e^{-x}\{I_0(x)+I_1(x)\},\qquad x=1/(2\sigma^2),\nonumber\\
 \mu_2&=1-\sigma^2(1-e^{-1/\sigma^2}).\label{eq:bessel}
\end{align}
Here $I_j$ is the modified Bessel function. For clarity, angular integration gives
\[
 \mu_j=\frac{2}{\sigma^2}\int_0^\infty r e^{-(r^2+1)/\sigma^2} I_j(2r/\sigma^2)\,dr
 = e^{-u} u^{j/2}\sum_{k\ge0}\frac{\Gamma(k+1+j/2)u^k}{k!(k+j)!},\quad u=1/\sigma^2.
\]
This follows by expanding the angular exponential in positive and negative powers of the unit phase. For $j=2$ sum the series using $1/(k+2)=\int_0^1t^{k+1}dt$. For $j=1$ the beta integral rewrites the sum as
$\pi^{-1/2}\int_0^1e^{ut}t^{1/2}(1-t)^{-1/2}dt$.
Set $t=(1+\cos\theta)/2$ to obtain \eqref{eq:bessel}. Both moments are positive and tend to one at zero noise by dominated convergence. As $\sigma\to\infty$ they are asymptotic to $\sqrt\pi/(2\sigma)$ and $1/(2\sigma^2)$. Define
\[
 a=\min(1,\mu_1^4,\mu_2\mu_1^2)>0 .
\]
Thus $a\ge c_0(1+\sigma)^{-4}$ with an absolute constant. These are the possible products for a correct successor, including wraparound, the doubled row at $s=1$, and the trivial cancellation at $s=0$.

In the rephased coordinates let $C=(1,\ldots,1)/\sqrt p$. The at most four scaled overlaps have joint law
\[
 1+\epsilon\sqrt p\, z_i+\epsilon\|C+\epsilon z\|\,\zeta_i,
\]
where, conditional on the spherical auxiliary direction $z$, the $\zeta_i$ are independent copies of a scaled complex sphere coordinate $\sqrt p\,z_1$ with law independent of $z$. For $k\le4$ put
\[
 b_k=\left(\prod_{j=1}^k(1-j/p)\right)e^{k+1}
       (1-(k+1)/p)^{p-k-1}-1,
 \quad
 B_p=2\left(b_4+4b_1+\frac{4\epsilon}{(1+\epsilon^2)\sqrt{2p}}\right).
\]
The finite-dimensional Gaussian approximation for sphere coordinates is classical \cite{df}. The total variation distance between $k$ scaled sphere coordinates and independent standard complex Gaussians is at most $b_k=O(1/p)$. Indeed the joint density divided by the Gaussian density at squared radius $v$ is
$\prod_{j=1}^k(1-j/p)e^v(1-v/p)_+^{p-k-1}$ by the beta integral. Its maximum is at $v=k+1$. Integrate the positive part of the excess. Unused coordinates may be padded to four.

Replace the $\zeta_i$ first at cost $4b_1$ in variation. Given $z$, replace the conditional Gaussian scale $\|C+\epsilon z\|$ by $\sqrt{1+\epsilon^2}$. If their ratio is $r$, total variation is bounded by
$\sqrt{1-(2r/(1+r^2))^{2k}}\le\sqrt k\,|1-r^2|$
by Cauchy--Schwarz on the square roots of the two densities and direct integration of their product affinity. Since $\E(\operatorname{Re} C^* z)^2=1/(2p)$, the mean cost is at most the last term inside parentheses in $B_p$. Finally replace the selected coordinates of $z$ at cost $b_4$. We have obtained independent $1+\sigma Z_i$, so for any pattern of exponents
\[
 \left|\alpha_{p,n}-\prod_{i:n_i\ne0}\mu_{|n_i|}\right|\le B_p .
\]
The factor of two converts total variation to error on a function of modulus one. In particular this is uniform $O(p^{-1/2})$ in $\epsilon$.

\smallhead{Concentration despite shared rows.}
Call a main noise direction good when $\operatorname{Re} B_i^*g_i\ge-1/2$. Then
$\|B_i+\epsilon g_i\|\ge\sqrt{(1+\epsilon^2)/2}$ even at $\epsilon=1$. For a fixed good direction and auxiliary label $q$, the random variable
$D_q=\sqrt p(B_i+\epsilon g_i)^*(C_q+\epsilon z)$
has density at most $1/(\pi A_0^2)$ with $A_0=\epsilon\sqrt{(1+\epsilon^2)/2}$ by the scaled coordinate density. Integration inside and outside radius $A_0$ shows $\E_z|D_q|^{-3/2}\le5A_0^{-3/2}$. Changing $g_i$ by $v$ gives
\[
 \|D'_q-D_q\|_{L^3(z)}\le
 \sqrt p\,\epsilon |v^* C_q|+2\epsilon^2\|v\|,
\]
using the fourth moment $2p/(p+1)$ of a scaled coordinate. Apply H\"older to
$|\phi(D'_q)^{n_i}-\phi(D_q)^{n_i}|\le2|n_i||D'_q-D_q|/|D_q|$.
Average over $q$ using $p^{-1}\sum_q\sqrt p\,|v^*C_q|\le\|v\|$. The change in $M$ is at most $19|n_i|\|v\|$, since $2\cdot5^{2/3}\sqrt2(1+2\epsilon)/\sqrt{1+\epsilon^2}<19$. Telescope over at most four good directions and use $\sum |n_i|\le4$.

Generate each direction by normalizing an independent standard real Gaussian in dimension $2p$. Restrict to good directions and radii at least $\sqrt p$. The excluded probability is at most
\[
 \beta_p=4\{(3/4)^{p-1}+(\sqrt{\mathrm e}/2)^p\}
\]
by the beta tail of a complex coordinate and the chi-square Chernoff bound. Normalization is $2/\sqrt p$-Lipschitz there. Thus each real component of $M$ is $152/\sqrt p$-Lipschitz on that set. Extend separately by the infimum of the value plus the Lipschitz constant times distance, and clip to $[-1,1]$. Each extended mean differs from the original by at most $2\beta_p$. Gaussian Lipschitz concentration \cite{vershynin} and a union bound now give, when $\beta_p\le t/8$,
\[
 \Pp\{|M-\E_g M|>t\}
 \le \beta_p+4\exp[-p t^2/(32\cdot152^2)].
\]
This extension avoids a singular global lower bound for the norm of a perturbed main vector.

\smallhead{A finite sufficient choice.}
Take $t=a/8$ and confidence parameter $0<\xi<1$. Sufficient conditions for failure probability at most $\xi$ are
\begin{equation}
\begin{gathered}
 B_p\le a/2,\quad p\ge16/a^2,\quad \beta_p\le t/8,\quad
 L\ge 2048 a^{-4}\log(4p^2/\xi),\\
 2p^2L\{\beta_p+4\exp[-p t^2/(32\cdot152^2)]\}\le\xi/2 .
\end{gathered}\label{eq:noisefinite}
\end{equation}
Union bound over both sides, all comparisons and auxiliary bases. Off the exceptional event, the correct conditional mean in \eqref{eq:cond} exceeds any competitor by at least
\[
 \frac{p((3a/8)^2-(a/8)^2)-1}{p-1}\ge a^2/16.
\]
Conditional on the main errors and the chosen bases, the score differences are independent across auxiliary pairs and lie in $[-2,2]$. Hoeffding bounds the loss of comparison by $\exp(-L a^4/2048)$. Another union bound proves the conditions. For each fixed noise, take $\xi=1/p$ and $L$ as in Theorem~\ref{th:noisyorder}. These conservative inequalities eventually hold. They do not locate the transition at $p=127$.

\smallhead{Prediction.}
First reorder by the true labels without conditioning on any success event. This analysis uses two independent basis noise matrices. Each is $\epsilon G \Lambda^{-1}$ with $G$ an independent circular Gaussian matrix of entry second moment $1/p$ and $\Lambda$ its diagonal matrix of column lengths. With probability tending to one $\max_i|\Lambda_{ii}-1|=o(1)$ by exponential tails and $\|G\|_{\op}=O(1)$ by the net argument of Appendix~A in real dimension $2p$. Replacing the error matrix by $\epsilon G$ costs $o(\epsilon)$ in operator norm. Multiplication on the right by the fixed Fourier change of basis preserves the Gaussian law of the replacement.

For every fixed unit catalogue input $x$, $\|G^*x\|=1+o(1)$ simultaneously on all $p^2$ inputs by Gaussian tails and a union bound. The input-side error $b_x$ after the product and the true output basis change therefore has norm at most $(2+o(1))\epsilon$. Conditional on input noise alone, the additional error is the output change error acting on a fixed vector $v_x$ of norm at most one. For the independent output Gaussian matrix, uniformly over the catalogue,
$\|Gv_x\|\le1+o(1)$ and $|b_x^*Gv_x|\le o(1)\|b_x\|$, by the same tails, for example at tolerance $p^{-1/4}$. Expanding the squared error gives at most $(5+o(1))\epsilon^2$. On simultaneous correct ordering the actual and hypothetical predictions coincide. Intersecting the two high-probability events completes the proof.
\end{proof}

\end{document}